\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array,tabularx}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\usepackage[margin=1in]{geometry}
\usepackage{microtype,enumitem,xcolor}
\usepackage{url}
\usepackage[colorlinks=true,linkcolor=blue!45!black,urlcolor=blue!45!black,citecolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Levine's two-hat success probability is at most .3508},
pdfauthor={ChatGPT, research assistance},
pdfsubject={The computer-assisted bound 449/1280, its proof, provenance, and related work},
pdfkeywords={Levine hat puzzle, Fourier analysis, affine hints, exact arithmetic, computer-assisted proof}}
\usepackage{fancyhdr}
\setlist{nosep,leftmargin=1.6em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Prob}{\mathbb P}
\newcommand{\F}{\mathbb F_2}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Sstar}{S_*}
\title{Levine's two-hat success probability is at most .3508}
\author{Consolidated research report prepared with ChatGPT}
\date{December 4, 2026}
\begin{document}
\maketitle
\begin{abstract}
It is shown that the success probability of Levine's two-hat problem is
at most \(449/1280=.35078125\). This success probability is known to be
at least \(.35\). In this problem, there are two players, each with an
infinite stack of hats on their heads with two i.i.d.\ uniform colors,
and the goal is for both players to point to a hat on their own head
of a prescribed color (say black).
\end{abstract}
\clearpage
\tableofcontents
\newpage
\section{Main result and its scope}\label{sec:main}

Two players have independent countably infinite stacks of independent fair
black and white hats. Each sees the other player's entire stack and
measurably selects a finite position on their own stack. They win when
both selected hats are black. Let \(V_2\) denote the supremum of this
winning probability. This is the two-player infinite-stack problem, not
the game with only two hats. Conditioning on all strategy random seeds
shows that randomization cannot improve the supremum.

Write \(X=(X_i)_{i\ge1}\) and \(Y=(Y_j)_{j\ge1}\) for independent
fair signs, with \(+1\) denoting black. Alice chooses \(f(Y)\), and
Bob chooses \(g(X)\). Define
\[
 S(f,g)=\E X_{f(Y)}Y_{g(X)},\qquad
 S(f)=\sup_g S(f,g),\qquad S_* = \sup_f S(f).
\]
Each selected own sign has mean zero. Expanding the two success
indicators gives the signed normalization used by
Heilman--Tamuz~\cite{heilman}:
\begin{equation}\label{eq:normalization}
 P_{\rm win}(f,g)=\frac{1+S(f,g)}4,\qquad
 V_2=\frac{1+S_*}{4}.
\end{equation}

\begin{theorem}[Strongest unrestricted bound obtained]\label{thm:global}
The exact finite certificate identified in Section~\ref{sec:verification},
together with the analytic argument below, gives
\begin{equation}\label{eq:global-bound}
 \boxed{\frac7{20}\le V_2\le\frac{449}{1280}=0.35078125.}
\end{equation}
Equivalently, \(S_*\le129/320\). The upper bound applies to all
measurable selectors returning a finite index almost surely, with no
restriction on the number of observed coordinates or on the number of
possible outputs.
\end{theorem}

This is the computer-assisted result of the November 30 investigation,
consolidated here with its December 3 continuation. Their computational
provenance and reproduction instructions are recorded in
Section~\ref{sec:verification}. It is not a numerical bound asserted
by the public references. The April 2026 version of Bouquet et
al.~\cite{bouquet} records \(7/20\le V_2\le81/224\).
The later public note by Song~\cite{song2026}, also cited by
Ruget~\cite{ruget2026}, reports the computer-assisted upper bound
\(17/48\); its verification status is discussed in
Section~\ref{sec:literature}. The specialized finite classification and
coupling certificates needed for \eqref{eq:global-bound} are additional
work in the accompanying computational package.

The exact difference between the strongest bound here and the conjectured
answer is
\[
 \frac{449}{1280}-\frac7{20}=\frac1{1280}.
\]
It exceeds the requested fallback by
\(449/1280-3501/10000=109/160000\). Thus this report does not resolve
either requested unrestricted target. The distinction between global and
restricted results is summarized below; all error probabilities in the
restricted hypotheses are unconditional.

\begin{center}
\begin{tabularx}{\textwidth}{@{}L{0.24\textwidth}L{0.25\textwidth}Y@{}}
\toprule
Conclusion & Winning bound & Scope \\
\midrule
Theorem~\ref{thm:global} & \(449/1280\)\newline\(=0.35078125\) & All measurable strategies; exact computer-assisted certificate.\\
Theorem~\ref{cont:thm:fixedtail} & \(7/20=0.35\) & One selector has the fixed cyclic continuation and mixed-head error at most \(9/80\).\\
Corollary~\ref{cont:cor:restricted} & \(7169/20480\)\newline\(=0.350048828125\) & One selector has a three-class cyclic coarsening with error at most \(9/5120\).\\
Theorem~\ref{cont:thm:obstruction} & Method threshold \(359/1024\) & An obstruction to a local proof method; not a bound for \(V_2\).\\
\bottomrule
\end{tabularx}
\end{center}

Throughout the main proof set
\begin{equation}\label{eq:target}
 B=\frac{129}{20},\qquad s_0=\frac B{16}=\frac{129}{320},
 \qquad \varepsilon=\frac{13}{2}-B=\frac1{20}.
\end{equation}
The earlier intermediate result \(1797/5120\) is superseded. Its
certificate remains part of the original archive, but its proof is not
needed as an intermediate step in the argument presented here.

\subsection{The lower bound and the cyclic pair}\label{sec:cyclic}
Partition each visible stack into successive triples. The forward selector $f_0$ finds the
first nonmonochromatic triple and chooses its unique cyclic transition
$Y_i=+1$, $Y_{i+1}=-1$. The reverse selector $g_0$ uses the opposite orientation. Each triple
is monochromatic with probability $1/4$, so the first mixed triple exists
almost surely. The first coefficient block for Alice is
\[
 A_0=\frac14\begin{pmatrix}1&-1&0\\0&1&-1\\-1&0&1\end{pmatrix},
\]
and Bob's is its transpose. Earlier monochromatic blocks have vanishing
first-level coefficients by color reversal. This is the standard cyclic reset construction~\cite[Section 2.1]{buhler}; see also the disjoint-block strategy in \cite[Section 2.2]{karivvanaltenyeroshkin}. The signed score is thus
\[
 \sum_{\ell=0}^{\infty}16^{-\ell}\|A_0\|_F^2
 =\frac{3/8}{1-1/16}=\frac25,
\]
which gives winning probability $7/20$ through
\eqref{eq:normalization}. The computation may first be made with a
finite cutoff on the number of triples; the probability of reaching the
cutoff tends to zero, which justifies the displayed infinite sum.


\section{Related work and attribution}\label{sec:literature}

\paragraph{Origins and early strategies.}
Levine's problem was publicized by Tanya Khovanova in April 2011,
with explicit attribution to Lionel Levine~\cite{khovanova}.
Its origins are connected with questions about random stacks in growth
models; Friedrich and Levine's work on fast simulation supplies that
historical setting~\cite{friedrichlevine}. No theorem about aggregation
or simulation from that paper is an ingredient of the bound proved here.
The present report concerns the two-player problem with independent fair
hat colors and measurable selectors. Results for different numbers of
players or different information rules require separate comparisons.

The early preprint by Kariv and Yeroshkin~\cite{karivyeroshkin}
studied the cooperative two-player game. Its later three-author version,
with van Alten, developed finite-strategy computation and recursive
extensions~\cite{karivvanaltenyeroshkin}. These references belong to one
evolving arXiv record, whose authors and title subsequently changed;
the bibliography therefore identifies the versions explicitly.
The recursive triple construction attaining $7/20$ is an established
benchmark. The published account credits independent 2014 discoveries
by Carter, Reyes, Rosenberg, and Tiefenbruck, and by Kariv and
Yeroshkin~\cite[\S 2.1]{buhler}. Its value and the associated reset
calculation are used here; the construction is not a contribution of
this report.

\paragraph{The direct finite-computation predecessor.}
Buhler et al.~\cite[\S 3]{buhler} introduced balanced matrix hints,
enumeration of equality patterns among columns, and optimization of the
responding player's choice. Their $8\times14$ affine hint gives
$81/224$. In the raw-width normalization used here, the corresponding
seven-frequency cap is exactly $25/4$, since
\[
 \frac14+\frac{25/4}{4\cdot14}=\frac{81}{224}.
\]
The original certificate reproduces this cap and the fourteen-slot
set-partition reduction. Their larger $16\times30$ experiment found
value $0.35625$ in that hinted game, a construction rather than a
certified upper bound.

Song~\cite[Theorems 1--2]{song2026} subsequently reports the exact
four-dimensional hint value $57/160$ and the unrestricted upper bound
$17/48$ from a five-dimensional search. His common-row relaxation,
frame and hyperplane averaging, exhaustive partition tables, symmetry
reduction, and coupled bounds are directly related to the methods here.
The public repository includes programs and logs; the note is
computer-assisted and not peer reviewed. This bibliographic revision
did not rerun its exhaustive computation. Its annealing values are
lower bounds on hint-game maxima, not upper bounds on $V_2$.

\paragraph{Substitution and finite best responses.}
Ruget~\cite{ruget2026} unifies resets and shifts through a substitution
identity (Theorem~3) and proves that every finite Carter strategy is a
best response to itself (Proposition~6). These are related to the reset
and response arguments used here. His Section~6 reports an independent
program confirmation of the hint value $57/160$ and its eleven optimal
classes. It does not independently verify Song's full $17/48$
computation. Ruget's new bound $V_3\le27/80$ concerns three players,
so it is not a two-player upper bound.

\paragraph{Fourier and optimal-response formulations.}
Heilman and Tamuz~\cite{heilman} express the winning probability as
$(1+S)/4$ and identify $S$ with a transpose pairing of the first-level
Fourier coefficient matrices of the selectors' level sets. This is a
direct analytical predecessor of the signed formulation used here.
Their application of Fourier-energy estimates gives upper bounds
$0.37406$ and $0.37193$; these numerical estimates are not inputs to
$449/1280$. O'Donnell~\cite{odonnell} supplies standard background for
Walsh characters, orthogonality, Parseval's identity, and level-one
coefficients. The independence supplied by our marker embedding and
the treatment of unused physical hat coordinates are proved explicitly
in this report, so their precise scope can be checked independently.

The energy method's genealogy includes Chang's additive-combinatorial
inequality~\cite{chang} and the elementary entropy proof of its Boolean
level-one form by Impagliazzo, Moore, and Russell~\cite{impagliazzo}.
The latter also credit Talagrand's earlier work~\cite{talagrand}.
These references explain the analytic route taken by Heilman and Tamuz;
the finite classification below does not invoke a Chang or Talagrand
estimate. In particular, citing that route should not suggest that the
present constant follows by optimizing a previously published
Fourier-energy bound.

\paragraph{Related graph and measurable frameworks.}
Alon, Friedgut, Kalai, and Kindler~\cite{alonetal} relate the multiplayer
problem to independent sets in Hamming powers of suitable graphs and
prove strict decrease of the optimal success probability with the
number of players. That strict-decrease theorem was also independently
proved by Buhler et al.~\cite[\S 4.2]{buhler}.
Their graph formulation includes a relaxation to
larger families of winning sets. It provides useful structural context,
but its graph theorems are not numerical premises of the present proof.
Their Lemma~2.7 also records the general principle of optimizing a
response after fixing the other strategy. Our pointwise maximization
uses that elementary principle, with attainment and measurability
handled for the particular countable set of physical coordinates.

Bouquet et al.~\cite{bouquet} give a measurable integral framework,
finite-height constructions, recursive strategies, and an optimal-response
formula for their enlarged measurable strategy class in Theorem~36.
We cite the April 2026 second
version, rather than silently combining statements from different
versions. Its Proposition~37 concerns the first-black-hat strategy's
optimal response; it is not a theorem asserting global optimality of
the cyclic triple strategy. Its recursive constructions and finite
lower bounds are related to the benchmark and continuation arguments
here. The finite-output reduction needed here is proved directly in
this report, while arbitrary measurable dependence on the observed
stack is retained. None of those constructions supplies
the unrestricted upper bound $449/1280$.

\paragraph{Standard methods behind the certificate.}
Representing an equality pattern by a restricted-growth string is a
standard way to enumerate set partitions. Nijenhuis and Wilf's treatment
of combinatorial generation~\cite{nijenhuiswilf} and Knuth's systematic
account~\cite{knuth} are appropriate methodological references. Our
coverage argument must still establish that each physical-label
identification is represented and that each symmetry reduction preserves
the relevant objective. In particular, retaining identifications shared
by two halves of a table is a problem-specific requirement. General
generation algorithms do not establish that requirement on their own.

The binary character tables, linear changes of coordinates, and small
projective configurations have standard coding-theoretic counterparts;
MacWilliams and Sloane~\cite{macwilliams} provide background. No coding
bound from that monograph is substituted for an inequality about the
hat selectors. Nonnegative rational combinations of valid inequalities
are ordinary linear-programming certificates, in the sense developed
in standard texts such as Schrijver~\cite{schrijver}. The prefix searches
also use the branch-and-bound principle associated with Land and
Doig~\cite{landdoig}. These general methods explain how a finite search
can prove a universal claim, while the individual completion bounds,
integer scalings, and admissible symmetries require their own proofs.

Applegate, Cook, Dash, and Espinoza~\cite{applegate} explain how numerical
linear-programming calculations can be followed by exact rational
certification. This is methodological context for separating exploratory
optimization from exact proof. Their solver is not a dependency of the
custom integer and rational verifiers used here.
The specific additional work of this investigation consists
of the coupled local classifications, their exceptional-family repairs,
and the transfer back to arbitrary measurable selectors while preserving
physical hat labels. The stated constant depends on those arguments
and on the exact certificate premises documented in this report.
Attribution to the earlier frameworks therefore remains separate from
the verification of these additional premises.

\subsection{Public-repository check}\label{sec:public-repositories}

A public-source check completed on December 4, 2026 covered Zenodo,
Hexagon, TheoremDB, and arXiv, together with site-restricted
searches for HAL, OSF, Figshare, and GitHub. Searches used the problem's
name, the phrases ``hat game'' and ``hat puzzle,'' and the proposed
numerical endpoints $449/1280$, $0.35078125$, $0.351$, and $0.3501$.
The subsequent inspection of Ruget's HAL paper and its reference~[11]
located Song's public repository~\cite{ruget2026,song2026}, correcting
the earlier search's incomplete $81/224$ summary.
The strongest publicly reported upper bound located is now
\[
 V_2\le\frac{17}{48}=0.354166666\ldots.
\]
The search did not locate a public source establishing the specialized
$449/1280$ certificate or an unrestricted bound below $0.3501$.
The report's stronger computer-assisted bound depends on the accompanying
certificate described in Section~\ref{sec:verification}.

\paragraph{Zenodo.}
The open record \href{https://doi.org/10.5281/zenodo.10687792}
{10.5281/zenodo.10687792} contains a repository copy of the already cited
Buhler et al. paper~\cite{buhler}. It records the article's 2021
publication date, although the deposit was created in February 2024.
It provides a public location for the established interval
$7/20\le V_2\le81/224$, not a new improvement. The bibliography retains
the authors' names from the article, correcting the deposit metadata's
misspelling of Buhler and incorrect initial for van Alten.

\paragraph{TheoremDB.}
The public problem record P2912~\cite{theoremdbproblem} records the
interval $7/20\le V_2\le81/224$ and an open sharp-value question in its
July 28, 2026 snapshot. Its computational record R448 and associated
trace R453~\cite{theoremdbreplay} report an independent Bell--14 replay
with $190,899,322$ partitions and $3,920$ maximizers at $81/224$.
The public page marks replay material as partial and states that source
files are not attached. We cite the documented computation without
claiming to have downloaded or rerun its code.

These public records do not establish the specialized larger classifications
used for $449/1280$.

\paragraph{Hexagon and other indexes.}
The complete displayed \href{https://hexagonmath.org/search?per_page=100}
{Hexagon catalogue}, then containing $2,501$ works on $26$ pages,
was searched for ``Levine,'' ``hats,'' ``hat game,'' ``hat puzzle,'' and
``hat problem.'' No relevant record was located. This was a scan of
catalogue metadata, including abstracts and comments, rather than a
full-text search of every PDF. Beyond the HAL and GitHub sources
identified above, the other repository searches produced no additional
stronger unrestricted endpoint. These
negative results describe the search performed, not a proof that no
unindexed or newly deposited work exists.

\section{Reduction to a finite character problem}\label{sec:reduction}

\subsection{Finite outputs and optimal responses}

A countable-output selector may be replaced outside its first $n$ outputs
by a fixed output. The probability of an edit tends to zero. Editing one
player on an event of probability $e$ changes the signed score by at
most $2e$. Consequently every strict counterexample to $S_*\le s_0$
has a finite-output counterexample. Arbitrary measurable dependence on
the visible stack is retained; no approximation by a union of intervals
is needed. This direct output truncation suffices for the upper bound.

Embed the original visible sequence into the even positions of a new
iid stack, and let $f$ ignore all odd positions. Translating Bob's
choices to the corresponding even positions preserves the original
pair's payoff and the number of Alice's output labels. The unused odd
coordinates supply coefficients equal to zero. Write $f$ for this
embedded selector. For its outputs $1,\ldots,n$, let
\[
 a_{ij}=\E[\ind_{\{f(Y)=i\}}Y_j],\qquad
 b_j(x)=\sum_{i=1}^n x_i a_{ij}.
\]
These are the level-one Fourier coefficients of the output partition.
For a second selector let $c_{ji}=\E[\ind_{\{g(X)=j\}}X_i]$.
Independence gives the coefficient pairing
$S(f,g)=\sum_{i,j}a_{ij}c_{ji}$; this is the formulation of
Heilman--Tamuz~\cite[Lemma 3.1]{heilman}.
The coordinate signs form an orthonormal family in $L^2$ of the
countable product space. Bessel's inequality gives
$\sum_j a_{ij}^2\le\E\ind_{\{f=i\}}^2\le1$ for each $i$.
These Fourier facts are standard~\cite[Sections 1.3--1.4]{odonnell}.
Since there are only finitely many $i$, it follows that
$b_j(x)\to0$ as $j\to\infty$ for each $x\in\{-1,1\}^n$.
Every nonzero maximum or minimum is attained, and a reserved coordinate
attains zero when needed. Hence
\[
 S(f)=\E_X\max_j b_j(X),\qquad
 \E_X\bigl(\max_j b_j(X)-\min_j b_j(X)\bigr)=2S(f).
\]
The second identity uses the symmetry $X\mapsto-X$.

\subsection{The independent marker embedding}

Choose $d\ge\max(n,4)$, set $q=2^d$, and assign Alice's output $i$ the
standard basis marker $e_i\in\F^d$. Put $R(Y)=e_{f(Y)}$ and
$\chi_a(r)=(-1)^{a\cdot r}$. As $a$ ranges uniformly over $\F^d$,
the signs $(\chi_a(e_1),\ldots,\chi_a(e_n))$ are independent and fair.

For each frequency $a$, choose indices $u_a,v_a$ attaining the maximum
and minimum of $\E[\chi_a(R(Y))Y_j]$. Write
\[
 G_a(Y)=Y_{u_a}-Y_{v_a},\qquad
 w_a=\E[\chi_a(R(Y))G_a(Y)].
\]
Then $w_a\ge0$, $w_0=0$, and the total raw width satisfies the exact identity
\begin{equation}\label{eq:width}
 T_d:=\sum_{a\ne0}w_a=2qS(f).
\end{equation}
For fixed $d$, only finitely many physical hat coordinates occur in
these chosen extremal pairs. The selector itself may still depend on
infinitely many visible coordinates. The bounds below are pointwise
in its row choice, so such additional dependence is allowed throughout.
If $u_a=v_a$, both extrema are zero. Replacing that loop by two distinct
ignored hats preserves every actual score. Thus the loop-free finite
classification applies to the same $T_d$.

\subsection{Actual Fano sections}

A Fano section is a three-dimensional frequency subspace, with zero
omitted. Its actual score is the sum of its seven $w_a$. The finite
seven-frequency maximum is
\begin{equation}\label{eq:fano-cap}
 \E\max_{r\in\F^3}\sum_{a\in\F^3\setminus\{0\}}
       \chi_a(r)(Y_{u_a}-Y_{v_a})\le\frac{25}{4},
\end{equation}
for arbitrary physical label identifications. This is the signed form of the eight-row, fourteen-column affine-hint
calculation of Buhler et al.~\cite[Section 3]{buhler}, independently
represented in the Bell--14 certificate described in
Section~\ref{sec:certification}. The raw cap $25/4$ is not a new
improvement over that hint. Indeed, averaging it over all Fano sections
gives $T_d\le25(q-1)/28$, hence $S(f)\le25/56$ and the earlier
winning bound $81/224$. The improvement below uses actual maximality
and compatibility between larger sections.

Choose a Fano section $H$ whose actual score $A$ is globally maximal.
Every nonzero coset outside $H$ contains eight frequencies, and there are
$q/8-1$ such cosets. If all their actual scores were at most $B$, then
\[
 T_d\le\frac{25}{4}+\left(\frac q8-1\right)B
 =\frac{qB}{8}-\left(B-\frac{25}{4}\right)<\frac{qB}{8},
\]
contrary to $S(f)>B/16$ and \eqref{eq:width}. Some four-dimensional
extension $K$ of $H$ therefore has complementary actual score $J>B$.
The original $H$ remains maximal among the fifteen Fano sections of $K$.
In formulas on $K$, the local row is the restriction of the full marker
to a chosen basis of $K$. We denote it by $R_K(Y)$ and abbreviate it to
$R(Y)$ when the local domain is understood.

If $T=A+J$ is the actual score on the fifteen nonzero frequencies of $K$,
each frequency belongs to seven of those fifteen sections. Thus
\begin{equation}\label{eq:anchor-lower}
 7(A+J)\le15A,\qquad A\ge\frac78J>\frac78B.
\end{equation}
This distinction between actual maximality and a standalone maximum is
essential: all subsequent complement averages concern the same actual
row rule $R(Y)$.

\section{The exact local classification}

\begin{lemma}[Finite classification]\label{lem:classification}
For $B=129/20$, a four-dimensional table with
an actually maximal Fano section and $J>B$ has one of the following
forms, up to an explicitly verified invertible
linear frequency change, a row phase, common pair reversal, and physical
label relabeling:
\begin{enumerate}
\item a literal twelve-frequency recursive three-head form;
\item the canonical five-head form;
\item the second five-head form;
\item the literal nine-head paired-star form.
\end{enumerate}
All other tables are excluded by the exact pruning inequalities or by
an explicitly retained nonnegative rational average of actual Fano
complements whose expected pointwise maximum is at most $B$.
The specialized enumeration and its recorded verification are identified
in Section~\ref{sec:verification}.
\end{lemma}

These symmetries transport the actual row rule together with the table.
A row phase translates the local row. Common pair reversal is implemented
by the global visible-color change $Y\mapsto-Y$, which preserves the iid
law and every transported actual score. Outside blocks undergo the same
change. Thus the use of these symmetries preserves the actual-complement
inequalities as well as the standalone maxima.

The catalogue selects exactly $4,194$ nonloop anchor representatives
whose standalone maxima exceed $7B/8$. The source searches every
eight-frequency extension, with arbitrary identifications with the anchor
labels and among the new labels. A complete tree is accepted only after
all its terminal alternatives are accounted for. A tree computed at a
smaller numerical cutoff may be reused at a larger cutoff. A tree
computed at a larger cutoff cannot support a smaller one.
There is also a direct reason that loops cannot occur in a strict local
counterexample: actual-section incidence gives $w_a\ge J-A>0$, because
$A\le25/4<B<J$. A loop would have actual score zero.

A nonnegative rational average of valid inequalities is a familiar
dual-certificate device~\cite{schrijver}; the actual coefficients and
their bounds here are specific to the hat-game certificate.
For a rational complement average $\Phi$, actual maximality gives
$J\le\E\Phi(Y,R(Y))$. If its standalone maximum has expectation at most
$B$, it contradicts $J>B$. Every retained scalar certificate is checked by
direct integer summation on its physical sign cube. The largest retained
scalar cap in the complete cover is $\frac{361}{56}$; it is at most the
asserted classification threshold.

\section{The three nonrecursive exceptional forms}

This section states the completed local inequalities used for the
nonrecursive forms. The source archives contain the full tables,
complement weights, exhaustive catalogue generators, coupling receipts,
and their independent arithmetic audits. The larger catalogues are
either included in the original global archive or regenerated by its
exact verifiers; they are not all contained in the smaller continuation
archive.
These local theorems already hold under
the weaker hypothesis $J\ge32/5$.

For a potential $\Phi(Y,r)$ define
\[
 \rho(Y,r)=\max_u\Phi(Y,u)-\Phi(Y,r),\qquad
 \eta=\E\rho(Y,R(Y)).
\]
If $\Phi$ is a convex average of actual complements and
$c=\E\max_r\Phi(Y,r)$, then $\eta\le c-J$.

\subsection{The two five-head forms}

The canonical form has ordered pairs
\[
\begin{gathered}
(1,2),(2,3),(1,3),(3,4),(1,2),(2,4),(1,4),(4,0),\\
(4,0),(2,3),(4,3),(3,0),(1,0),(2,0),(1,0),
\end{gathered}
\]
and the second form has ordered pairs
\[
\begin{gathered}
(0,1),(0,1),(2,3),(0,2),(1,2),(1,3),(0,3),(0,2),\\
(4,2),(4,3),(1,3),(4,1),(0,4),(2,4),(4,3).
\end{gathered}
\]
All five physical labels are distinct. Let $U(Y,r)$ denote the whole
fifteen-frequency polynomial and $A_h(Y,r)$ its Fano section with
normal $h$. The respective potentials are
\[
 \Phi=U-\frac15\sum_{h\in\mathcal N}A_h,\qquad
 \mathcal N=\{7,11,13,14,15\}\ \text{or}\ \{1,4,6,9,10\}.
\]
Each potential has
$c=13/2$ and ordinary fifteen-frequency maximum $25/2$. In each case the
complete finite certificate gives, for every sixteen-frequency outside
table $D$,
\[
 \E\max_r\bigl(|D(Y,r)|-2\rho(Y,r)\bigr)\le\frac{63}{5}.
\]
Since $J\ge32/5$ gives $\eta\le1/10$, each actual outside block is at
most $64/5$. The core and its outside cosets consequently give
\[
 T_d\le\frac{25}{2}+\left(\frac q{16}-1\right)\frac{64}{5}
 =\frac{4q}{5}-\frac3{10},
 \qquad S(f)<\frac25<s_0.
\]

\subsection{The literal paired-star form}

Its fifteen ordered pairs, in frequency order $1,\ldots,15$, are
\[
\begin{gathered}
(0,1),(0,2),(0,3),(4,5),(4,6),(4,7),(4,8),(0,4),\\
(1,4),(2,4),(3,4),(5,0),(6,0),(7,0),(8,0).
\end{gathered}
\]
The nine displayed physical labels are distinct. Its seven-complement
potential is explicitly
\[
 \Phi=U-\frac17\sum_{h=1}^7 A_h
 =\frac47\sum_{a\in\{1,\ldots,15\}\setminus\{8\}}
        \chi_a(r)(Y_{u_a}-Y_{v_a}).
\]
It has $c=727/112$, so $\eta\le51/560$ when $J\ge32/5$.
The finite block proof has two cases. Depending only on the fixed
coefficient table, it supplies either a penalty-four cap $1741/140$ or
a penalty-two cap $3533/280$. Both transfers give
\[
 \frac{1741}{140}+4\frac{51}{560}
 =\frac{3533}{280}+2\frac{51}{560}=\frac{64}{5}.
\]
The core maximum is $791/64$, and hence
\[
 T_d\le\frac{791}{64}+\left(\frac q{16}-1\right)\frac{64}{5}
 =\frac{4q}{5}-\frac{141}{320},\qquad S(f)<\frac25.
\]
The complete strong-half catalogue has $5,810$ profiles and all $5,810$
coupling trees are included. No independence between the two halves or
between separate outside blocks is used.

\section{The recursive core and its deficit}

Normalize the recursive table as follows, in frequency order $1,\ldots,15$:
\begin{equation}\label{eq:recursive-table}
\begin{gathered}
(0,1),*,(0,1),*,(0,1),*,(0,1),(2,1),\\
(2,0),(2,1),(2,0),(2,1),(2,0),(2,1),(2,0).
\end{gathered}
\end{equation}
The three physical head labels $0,1,2$ are distinct.
The asterisks occupy $L^*=\{2,4,6\}$, the nonzero frequencies of a
two-dimensional subspace. Let $H(Y,r)$ be the twelve specified terms and
$C(Y,r)$ the remaining three terms. The head polynomial vanishes off
the four-row plane $L^\perp=\{0,1,8,9\}$; its values at rows
$0,1,8,9$ are, respectively,
$8(Y_2-Y_1)$, $0$, $8(Y_0-Y_2)$, and $8(Y_1-Y_0)$.

The twelve Fano complements whose normals do not annihilate $L$ average
to
\begin{equation}\label{eq:recursive-potential}
 \Phi=\frac12H+\frac23C.
\end{equation}
Indeed a head frequency belongs to six of these complements and a
continuation frequency to eight. Therefore $J\le\E\Phi(Y,R(Y))$.

\subsection{Triangle and nontriangle continuations}

On a mixed head input, exactly one head row has value $16$ and all other
rows have head value at most zero. Any two continuation states differ
in two of the three nonzero characters, so the range of $C$ is at most
eight. Thus the same row uniquely maximizes $\Phi$. The continuation
is constant across the head plane, and its contribution on the mixed
event has mean zero under global color reversal.

On the monochromatic head event, collapse physical labels $0,1,2$ to
one fair sign and let $m=\E\max C$ for the resulting three-edge graph.
The exact potential maximum is
\begin{equation}\label{eq:continuation-cap}
 \E\max_r\Phi(Y,r)=6+\frac m6.
\end{equation}
For three nonloop edges,
$m=3-2\Pp(\text{all three edges are cut})$.
This follows from the product-one relation between the three characters;
global color reversal pairs the two possible products of the desired
edge signs. A forest has cut probability $1/8$, repetitions only increase
it, and a loop leaves at most two nonzero terms. Every nontriangle thus
has $m\le11/4$, giving
\[
 c:=\E\max_r\Phi(Y,r)\le\frac{155}{24}.
\]
This is slightly above $B=129/20$. Nontriangle continuations therefore
need the decoding argument in Section~\ref{sec:stronger}; they cannot
be discarded by this scalar cap. We first treat the triangle case.

\subsection{The eleven weighted classes}

There are $48$ oriented triangle tables on three fresh labels and $432$
tables using the collapsed head label and two fresh labels, with each
head occurrence independently represented by one of $0,1,2$. These
$480$ tables map to eleven representatives. Each map preserves the
continuation frequencies, so it transports the weighted polynomial
$6\Phi=3H+4C$, as well as the unweighted coefficient table.
For the count, the three triangle edges have $3!$ orders and $2^3$
orientations. If one vertex is the collapsed head, its two occurrences
have $3^2$ independent lifts. Thus the full list has
$3!\,2^3(1+3^2)=480$ entries; repeated fresh-label descriptions are harmless.

For every one of these forms,
\begin{equation}\label{eq:recursive-maxima}
 \E\max_r\Phi(Y,r)=\frac{13}{2},\qquad
 \E\max_r(H+C)(Y,r)=\frac{51}{4}.
\end{equation}
On mixed heads the two contributions are $6$ and $12$, respectively.
On monochromatic heads, a triangle has $\E\max C=3$, contributing
$1/2$ and $3/4$. Consequently the actual regret
\[
 \rho(Y,r)=\max_u\Phi(Y,u)-\Phi(Y,r)
\]
satisfies
\begin{equation}\label{eq:eta}
 \eta:=\E\rho(Y,R(Y))\le\frac{13}{2}-J<\frac1{20}.
\end{equation}

\section{The strengthened recursive block inequality}\label{sec:blocks}

An outside coset of the four-dimensional core consists of sixteen
frequencies. Factoring its extra character bounds its actual contribution
by $\E|D(Y,R(Y))|$, where
\[
 D(Y,r)=\sum_{a\in\F^4}\chi_a(r)(Y_{u_a}-Y_{v_a}).
\]
All physical labels may repeat, including labels in the core. For any
$\lambda\ge0$ put
\[
 F_\lambda(D)=\E\max_r\bigl(|D(Y,r)|-\lambda\rho(Y,r)\bigr).
\]
Pointwise comparison at the actual row gives
\begin{equation}\label{eq:soft-transfer}
 \E|D(Y,R(Y))|\le F_\lambda(D)+\lambda\eta.
\end{equation}
The row rule may depend on additional hats. No independence from the
regret or the block is required.

\subsection{Splitting into two halves}

Choose the specified nonzero row direction for the weighted class in
question. Split the sixteen frequencies into two parallel octets. With
quotient coordinate $z\in\F^3$ and fiber coordinate $t\in\F$, the
block is $A(Y,z)+(-1)^tD'(Y,z)$ after a coordinate change. Define
\[
 \rho_{\min}(Y,z)=\min_t\rho(Y,z,t),\qquad
 h(A)=\E\max_z\left(|A(Y,z)|-\frac32\rho_{\min}(Y,z)\right).
\]
Call a half strong if $h(A)>51/8$.

If both halves are weak, the triangle inequality and
$\rho(Y,z,t)\ge\rho_{\min}(Y,z)$ give
\begin{equation}\label{eq:weak-cap}
 F_3(D)\le h(A)+h(D')\le\frac{51}{4}.
\end{equation}
If at least one half is strong, put it first. The exact strong-half
coupling certificate proves
\begin{equation}\label{eq:strong-cap}
 F_{7/4}(D)\le\frac{205}{16}.
\end{equation}
The choice between \eqref{eq:weak-cap} and \eqref{eq:strong-cap} is
made from the fixed coefficient table, before averaging the hats.

\begin{lemma}[Finite recursive block certificate]
For all eleven weighted recursive triangle classes, the complete catalogue
contains every strong half up to the stated symmetries. Every canonical
strong half has a complete coupling tree establishing
\eqref{eq:strong-cap} for every second half, including every physical
label identification and all sixteen relative phases.
\end{lemma}

The completed strengthened certificate covers all $480$ lifted triangle
templates in eleven weighted classes. It contains $2,289$ canonical
strong-half profiles and $38,937,564,411$ coupling-search prefixes.
These are construction records from the original certificate;
the scope of the later audit is specified in Section~\ref{sec:verification}.

\subsection{Transfer at the target threshold}

Since $\eta<1/20$, the two cases give respectively
\[
 \E|D(Y,R(Y))|\le\frac{51}{4}+3\eta<\frac{129}{10}=2B,
\]
and
\[
 \E|D(Y,R(Y))|\le\frac{205}{16}+\frac74\eta
 <\frac{129}{10}=2B.
\]
The fifteen-frequency core has maximum $51/4$. Summing its other cosets,
\[
 T_d\le\frac{51}{4}+\left(\frac q{16}-1\right)2B
 =\frac{qB}{8}-\frac3{20}<\frac{qB}{8}.
\]
This contradicts \eqref{eq:width} when $S(f)>B/16$.
It excludes every recursive triangle, independently of overlaps between
different outside blocks. Each finite block inequality already permits
all overlaps with the core and within that block.

\section{Nontriangle continuations and the global conclusion}\label{sec:stronger}

\subsection{Nontriangle continuations give a nearly cyclic class rule}

Here the direct cap $155/24$ is slightly above $B$, so an additional
argument is necessary. Suppose, toward a contradiction, that there is
a finite-output selector with $S(f)>s_0$, and choose one having the
smallest possible number $n$ of physical output labels.
The extraction and classification above apply to this selector.

For a nontriangle continuation, let
$c=\E\max\Phi\le155/24$. On a mixed head input, departure from the
canonical head row to a different one of the three canonical rows
loses at least $8$ in $\Phi$: $C$ is unchanged across the head plane.
Every other departure loses at least $8/3$.
Let $\delta_N$ and $\delta_F$ be these two unconditional departure
probabilities. Actual maximality gives
\[
 8\delta_N+\frac83\delta_F\le c-J.
\]

Keep the three canonical rows in separate classes. Assign each of the
other thirteen rows independently and uniformly to one of those classes.
The average class error is $\delta_N+(2/3)\delta_F$, so some fixed
assignment has class error
\begin{equation}\label{eq:nontriangle-class-error}
 \delta\le\delta_N+\frac23\delta_F
 \le\frac{c-J}{4}
 <\frac14\left(\frac{155}{24}-\frac{129}{20}\right)
 =\frac1{480}.
\end{equation}
The assignment is fixed before the hats are sampled. It defines three
disjoint classes of the original physical output labels.

\subsection{A quantitative cyclic-class decoder}

We state the decoder in the form needed here and give its derivation.
It uses the separate exact quartet component of the original
certificate. Its complete enumeration was rebuilt and replayed in the
December 3 continuation and again for the repository package; the
receipts and reproduction instructions are described in
Section~\ref{sec:verification}.

\begin{lemma}[Cyclic-class decoder]\label{lem:class-decoder}
Suppose $f$ has finitely many outputs and $S(f)>s$. Partition its output
labels into three classes, and suppose the class selected by $f$ obeys
a cyclic rule on three visible hats, except on a mixed-input event of unconditional
probability at most $\delta$. Set
\[
 D_0=\frac{13}{4}-8s+8\delta.
\]
If $D_0<0$, the hypotheses are impossible. If $0\le D_0\le1/24$,
there are three distinct affine rows whose total mixed-input error
for the original selector is at most $\delta+D_0/2$.
If this number is less than $1/4$, all three rows are actual physical
outputs of the original selector.
\end{lemma}

Build a fresh independent marker embedding of the original physical
output labels, and append their two class coordinates. This construction
is separate from the normalized local rows used to find the classes.
The resulting markers $(e_i,c_i)$ remain linearly independent, so their
total-width identity is still $T=2qS(f)$. Within this decoder proof,
$d$ denotes the enlarged dimension and $q=2^d$ denotes its new size.
Correct the class coordinates
on the error set, keeping the other coordinates fixed, to obtain a row
map $R'$ with an exact cyclic projection. Changing one row changes half
the characters, each by magnitude two; the associated edge magnitude
is at most two. The corrected finite-row map still ignores infinitely
many reserved coordinates outside the fixed head triple, so its extremal
pairs exist. Let $T(R')$
denote its optimized total width. Evaluating the old extremal pairs at
$R'$, and then maximizing over pairs, gives
\[
 T(R')\ge T(R)-2q\delta>2q(s-\delta).
\]
Write $R'=(Q,Z)$, where $Q$ is its rank-two class projection and
$Z\in\F^{d-2}$. Put $N=q/4$ and group the frequencies into quartets
over $x\in\F^{d-2}$.

The exact quartet certificate partitions the maximizing quartet types
into $56$ sharp cyclic types, $168$ other sharp types, and the remaining
types. Choose a maximizing quartet for each character index $x$;
write $\mathcal A$, $\mathcal E$, and $\mathcal B$ for the sets of
indices whose chosen quartets belong to those respective type families.
If $V_x$ is the width of the quartet, put
\[
 d_x=\frac{13}{4}-V_x,\quad
 D=\frac1N\sum_xd_x=\frac{13}{4}-\frac{T(R')}{N},\quad
 a=\frac{|\mathcal A|}{N},\quad
 D_A=\frac1N\sum_{x\in\mathcal A}d_x.
\]
The finite premises are $d_x\ge0$ for every type, $d_x\ge1/8$ for
$\mathcal B$, and the compatibility inequalities
\[
\begin{aligned}
 d_e+2d_x+2d_{x+e}&\ge\frac14
       &&(e\in\mathcal E,\ x,x+e\in\mathcal A),\\
 2d_x+d_e+d_{x+e}&\ge\frac14
       &&(x\in\mathcal A,\ e,x+e\in\mathcal E),\\
 d_x+d_y+d_{x+y}&\ge\frac14
       &&(x,y,x+y\in\mathcal E).
\end{aligned}
\]
For each $\mathcal A$ type its prescribed sign has the form
$t_x(Q)=\epsilon_x(-1)^{c_x\cdot Q}$, with fixed
$\epsilon_x\in\{-1,1\}$ and $c_x\in\F^2$. Thus it is constant on
each of the three cyclic mixed branches, each of probability $1/4$.
For an $\mathcal A$ type, the unconditional mixed-input probability
that its fiber sign differs from its prescribed cyclic character is
at most $d_x/4$. All of these statements concern physical label
identifications, including shared labels. The verifier enumerates
$372,939$ quartet prototypes and all required compatibility cases.

We have $0\le D<D_0\le1/24$. If every non-$\mathcal A$ type has
deficit at least $1/8$, then $D\ge(1-a)/8$, so $a>1/2$ and
$D_A\le D-(1-a)/8$.
Otherwise choose $e\in\mathcal E$ of minimum deficit
$m<1/8$. This character is nonzero because $V_0\le3$: the constant
character has width zero, and any other character $h$ has width at most
$\sup_{u,v}\E|Y_u-Y_v|\le1$.
Pair the characters as $\{x,x+e\}$.
The three compatibility inequalities give pair-deficit lower bounds
$1/8-m/2$, $1/8$, and $1/8+m/2$ according as a pair has two, one,
or zero $\mathcal A$ endpoints. For an $\mathcal E,\mathcal E$ pair,
the last lower bound follows by averaging the two estimates
$d_x+d_{x+e}\ge2m$ and $d_x+d_{x+e}\ge1/4-m$; pairs containing
$\mathcal B$ use $d_{\mathcal B}\ge1/8$. Summing gives
\[
 D\ge\frac1{16}-\frac{m(2a-1)}4,
\]
which again forces $a>1/2$.

Put $t=2a-1>0$. The decoding viewpoint uses a restriction of the
linear-character code, the binary simplex construction with a constant
coordinate adjoined; compare the standard minimum-distance theory in
MacWilliams--Sloane~\cite[Chapters 1, 2, and 14]{macwilliams}.
It is not the full affine first-order Reed--Muller code.
Two distinct characters disagree on $N/2$ coordinates, so deleting the
$N(1-a)$ coordinates outside $\mathcal A$ leaves distance at least
$N/2-N(1-a)=tN/2$. Thus the character code restricted to $\mathcal A$ has
minimum Hamming distance at least $tN/2$. The nearest-codeword bound
on the three mixed branches gives total error at most
$F=D_A/(2t)$ whenever $F<1/8$.
Indeed, if a target has expected distance $e$ from a random codeword,
a closest codeword is at distance $m_0$, and the code distance is
$\Delta$, then the probability $p$ of a different codeword satisfies
$e\ge m_0+p(\Delta-2m_0)$. When $e<\Delta/2$, this gives
$p\le e/\Delta$. Each branch has probability $1/4$, and the sum of
its conditional expected Hamming distances is at most $ND_A$.
The condition $F<1/8$ ensures $e<\Delta/2$ on every branch.
In the first case above,
$D_A\le D-(1-a)/8\le D(2a-1)$, so $F\le D/2$.
In the second, put $h=1/4-4D$ and $k=1/8-D$.
Every non-$\mathcal A$ deficit is at least $m$, so
$D_A\le D-m(1-a)$. The pair bound implies $m\ge h/t$, hence
\[
 F\le\frac{k}{2t}-\frac{h}{4t^2}.
\]
For $D\le1/24$ we have $h\ge k$. The right side is increasing
on $0<t\le1$, with value $D/2$ at $t=1$.
Thus $F\le D/2\le1/48<1/8$, which also verifies the decoding
condition. Restoring the original class errors proves the bound
$\delta+D_0/2$. The decoded rows are distinct because their class
coordinates differ. A decoded row absent from the physical marker
image would produce an error on its entire mixed branch of probability
$1/4$, proving the last assertion of the lemma.

\subsection{Physical cyclic capture and a smaller residual game}\label{sec:capture}

For $s=s_0$ and \eqref{eq:nontriangle-class-error}, the decoder has
\[
 D_0<\frac{13}{4}-\frac{129}{40}+\frac1{60}
 =\frac1{24},\qquad
 \delta+\frac{D_0}{2}<\frac{11}{480}<\frac3{32}.
\]
Thus the selector is close to a cyclic rule on three actual physical
outputs. The following elementary capture argument explains the
specific radius $3/32$.

The three prescribed physical outputs are distinct. The visible head
triple and the triple of prescribed outputs may be relabeled separately;
the compatible opponent uses the reverse cyclic rule on that output
triple and selects from the original visible head triple.
Repair a selector by following its cyclic prescription on mixed head
inputs and keeping its original choices on monochromatic inputs.
Against an exactly repaired opponent, the prescribed head has margin
at least $1/2$ over another head and $1/4$ over a tail. These margins
hold with arbitrary measurable continuation and reuse of head labels.
For two exact compatible cores, the mixed--mixed rectangle contributes
$3/8$, the two mixed--monochromatic rectangles contribute zero, and
the monochromatic--monochromatic rectangle has probability $1/16$.

Let $g$ be the close selector, with mixed error $b\le3/32$, and take
a best response $h$ with ties resolved toward its prescribed head.
Write $b=b_H+b_T$ according to head and tail errors. Perturbing $g$
changes any coefficient difference by at most $4b<1/2$, so all errors
of $h$ are tail errors. Let their probability be $a$.
The monochromatic contribution that permits such a tail error is odd
under global sign reversal, exceeds $1/2-4b\ge1/8$, and differs
between two tails by at most $1/4$. Hence the error set of $h$ cannot
contain both $x$ and $-x$.

Here is a direct verification of these coefficient bounds. Normalize the
three visible head positions to $1,2,3$, let $M$ be their monochromatic
event, and write $T=Y_1=Y_2=Y_3$ on $M$. For a tail position $j$, its
monochromatic advantage over a head, against the repaired selector, is
\[
 q_j(x)=\E\bigl[\ind_M x_{g(Y)}(Y_j-T)\bigr].
\]
The fixed mixed-head contribution favors the prescribed head by $1/2$.
Since $\Pp(M)=1/4$, independence of a tail sign gives
$|q_j(x)|\le1/4$. Similarly $|q_j(x)-q_k(x)|\le1/4$ for two tails.
Each $q_j$ is linear in $x$, and hence odd. Errors at both $x$ and $-x$
would require some $j,k$ with $q_j(x)>1/8$ and $q_k(x)<-1/8$,
contradicting the difference bound. Resolving ties toward the prescribed
head gives the strict inequalities needed at $b=3/32$.

The two unilateral repair gains are at least $a/4$ and
$b_H/2+b_T/4$. The bilinear cross-term can only occur where both
selectors err. For a fixed error of $g$, the event that its old and
new selected signs differ has mixed-input mass $1/2$ for a head
error and $3/8$ for a tail error. Those events are antipodally
symmetric, so at most half their mass can lie in the error set of $h$.
The excess over the repaired pair is therefore at most
\[
 -\frac a4-\frac{b_H}2-\frac{b_T}4
 +4b_H\min(a,1/4)+4b_T\min(a,3/16).
\]
For fixed $b$ this expression is affine in $b_H$. Its maxima at the
two endpoints are, respectively,
\[
 \max\left(-\frac b2,-\frac1{16}+\frac b2\right),\qquad
 \max\left(-\frac b4,-\frac3{64}+\frac b2\right),
\]
both nonpositive for $b\le3/32$. Thus repairing the pair cannot
decrease its score.

On the monochromatic rectangle, collapse each equal head triple to one
independent fair sign. This gives a legal residual game, and the close
selector now uses at most $n-2$ own output labels. If $\sigma_k$ denotes the
best signed score available with at most $k$ such labels, returning to
the original selector $f$ gives
\[
 S(f)\le\frac38+\frac{\sigma_{n-2}}{16}.
\]
\begin{samepage}
By the minimal choice of $n$, $\sigma_{n-2}\le s_0$. Consequently
\[
 S(f)\le\frac38+\frac{s_0}{16}
 =\frac{2049}{5120}<\frac{129}{320}=s_0,
\]
a contradiction. This excludes every nontriangle continuation and
closes the final alternative of Lemma~\ref{lem:classification}.
Every strict counterexample has a finite-output counterexample, by
Section~\ref{sec:reduction}. Hence $S_*\le129/320$, and
\eqref{eq:normalization} proves Theorem~\ref{thm:global}.
\end{samepage}

\section{What the computational certificate proves}\label{sec:certification}

\subsection{Finite equality patterns}

Fourteen endpoint slots have exactly $\operatorname{Bell}(14)=190,899,322$
equality patterns. Each is represented once in restricted-growth order:
the first label is zero and a later slot either repeats an existing label
or introduces the next unused label. This is the standard canonical
set-partition encoding~\cite[Section 7.2.1.5]{knuth}; see also
Nijenhuis--Wilf~\cite[Chapters 11 and 27]{nijenhuiswilf}. The complete integer catalogue
evaluates the seven-frequency expected maximum of every pattern.
A separate public record of Bell--14 enumeration is TheoremDB
R448/R453~\cite{theoremdbreplay}; its public replay package is incomplete
because source files are not attached,
so it is not substituted for the accompanying computation used here.
The accompanying catalogue's rank is $4096$ times that maximum. Affine row changes and a common
reversal give explicit value-preserving orbits; the representative list
is checked against the complete rank array.

The integer scaling follows directly from color reversal. For a pattern
with $k\le14$ distinct labels and polynomial $P(Y,r)$,
\[
 \E\max_r P(Y,r)
 =2^{-k}\sum_{\substack{y\in\{-1,1\}^k\\y_1=1}}
       \left(\max_rP(y,r)-\min_rP(y,r)\right).
\]
Every difference between two Walsh rows is divisible by four. Thus each
summand is divisible by four, and $4096\,\E\max_rP$ is an integer.

For outside halves, named core labels stay fixed while fresh labels use
the same restricted-growth convention. In a fixed-half coupling, every
label used by that half becomes named for the second-half search. Thus
cross-half identifications are included rather than replaced by an
independence assumption.

\subsection{Valid removal of loops}

For a soft block objective, replace a zero loop by the difference of two
fresh independent signs. Conditional Jensen applies because the maximum
of absolute affine functions minus fixed regrets is convex in the added
mean-zero difference. The expected objective cannot decrease. Therefore
an upper bound for all nonloop tables covers all loop tables too.
For the initial width table, ignored actual hats preserve all actual
scores, as explained in Section~\ref{sec:reduction}.

\subsection{Prefix bounds and symmetry}

The finite search is an exhaustive backtracking search with certified
completion bounds, related to the general branch-and-bound principle
of Land--Doig~\cite{landdoig}. Its problem-specific pruning inequalities
are proved and checked in the certificate.
Appending one omitted edge changes a soft maximum by at most the absolute
value of that edge. Its expected absolute value is at most one.
Every depth-$p$ octet prefix therefore has completion upper bound equal
to its exact prefix value plus $8-p$. This remains valid when a later
edge shares labels with earlier edges.

Frequency translation multiplies an octet by a character; common pair
reversal negates it. Both preserve its absolute value. These operations,
together with fresh-label renaming, justify minimum-first-edge and
canonical-prefix normalization. In a coupling, independent normalization
of the two halves changes their relative character and sign. All eight
relative characters and both signs are retained. A relative phase is
fixed before expectation; it is never chosen separately for each hat word.

The main classifier also uses actual-section incidence inequalities and
rational complement supports. The independent derivation of every prune
is included as \texttt{classifier\_pruning\_audit.md}. In particular,
for an actual frequency score $w$,
\[
 J-A\le w\le A-\frac34J,
\]
and $h$ additional section caps $m_i$ imply
$7J\le(8-h)A+\sum_i m_i$. All divisions in the search preserve their
required sign. A failed auxiliary search falls back to a known elementary
cap and cannot silently certify a stronger bound.

\subsection{Exact arithmetic and independent checking}

The recursive potential is stored as the integer polynomial $6\Phi$.
Half and full objectives are compared by integer cross multiplication.
After the specified integer scaling, physical sign averages have
power-of-two denominators. Floating-point
optimizers were used only in separately labeled exploratory work, never
for a universal search prune or a successful completion decision.
The distinction between numerical discovery and exact rational
certification is also central to exact optimization~\cite{applegate}.
The present certificates use custom integer/rational programs; no claim
of verification by an exact LP solver or a formal proof assistant is made.

\begin{samepage}
The evidence distinguishes three tasks:
\begin{enumerate}
\item \emph{Coverage:} complete catalogue and tree identities, disjoint
      ranges, exact terminal statuses, and accounting of every leaf.
\item \emph{Arithmetic:} independent literal Walsh evaluation of the
      kernels, physical label folding, marginal sums, and phase arithmetic.
\item \emph{Transfer:} the mathematical implication from these finite
      inequalities to the unrestricted game, proved in the preceding
      sections.
\end{enumerate}
Receipt audits are not described as a second traversal of every original
search node. The package preserves source, inputs, logs, exact thresholds,
and hashes so that a full replay is possible. Partial or failed searches
are never promoted to proof premises.
\end{samepage}

\section{Verification, dependencies, and provenance}
\label{sec:verification}

The global result is the computer-assisted bound
\[
 B=\frac{129}{20},\qquad S_*\le\frac{B}{16}=\frac{129}{320},
 \qquad V_2\le\frac14+\frac{B}{64}=\frac{449}{1280}.
\]
Its proof has two distinct components: the analytic reduction for arbitrary
measurable selectors, and exact finite computations establishing the local
inequalities used by that reduction. The table below identifies the
dependencies of the stronger bound directly. The earlier $517/80$ component
establishes the intermediate bound $1797/5120$ and remains part of the
archived integration audit; it is not an additional mathematical hypothesis
of the stronger argument.

\begingroup
\small
\renewcommand{\arraystretch}{1.12}
\setlength{\LTleft}{0pt}
\setlength{\LTright}{\fill}
\begin{longtable}{@{}L{0.16\textwidth}L{0.50\textwidth}L{0.28\textwidth}@{}}
\toprule
Dependency & Statement used at $B=129/20$ & Evidence and scope \\
\midrule
\endfirsthead
\toprule
Dependency & Statement used at $B=129/20$ & Evidence and scope \\
\midrule
\endhead
\bottomrule
\endfoot
Normalization and markers &
$V_2=(1+S_*)/4$; finite-output approximation; the independent-marker identity
$T_d=2\cdot2^dS(f)$. Ignored coordinates provide attained zero coefficients. &
Analytic proofs, including the passage back to countably many outputs. \\
Seven-frequency cap &
Every physical Fano table has expected pointwise maximum at most $25/4$. &
Exact Bell--14 catalogue of $190,899,322$ equality patterns. \\
Actual maximality &
A strict counterexample yields a globally maximal Fano section of score $A$
and a four-dimensional extension with complement $J>B$ and $A\ge7J/8$. &
Analytic averaging and section-incidence identities; actual scores use one
common row rule. \\
Local classification &
Every remaining case is recursive, one of two five-head forms, or the
paired-star form. The largest retained scalar cap is $361/56<B$. &
$4,194$ complete anchors; $138,377,084,628$ selected prefixes;
$1,572$ retained tables in $103$ canonical classes. \\
Nonrecursive forms &
The three exceptional-family certificates give outside score at most
$64/5$ and, after summing with their cores, $S(f)<2/5$. &
Separate exact five-head, second-five-head, and paired-star certificates;
analytic transfer. \\
Recursive triangles &
For every outside table, either $F_3\le51/4$ or $F_{7/4}\le205/16$.
With mean regret $\eta<1/20$, either gives actual outside score $<129/10$. &
$480$ templates in eleven weighted classes; $2,289$ strong-half profiles;
$38,937,564,411$ coupling prefixes. \\
Nontriangle decoder &
The class error is $\delta<1/480$. Quartet compatibility gives
$D_0<1/24$ and physical mixed-input error $<11/480<3/32$. &
$372,939$ quartet prototypes and their compatibility enumerations;
analytic character-code decoding. \\
Capture and induction &
A minimal-output counterexample satisfies
$S(f)\le3/8+(129/320)/16=2049/5120<129/320$. &
Analytic repair, a legal residual game with two fewer outputs, and
finite-output minimality. \\
\end{longtable}
\endgroup

The finite statements retain every physical-coordinate identification
inside a tested table and between that table and its core, together with
the required relative phases. Summing the resulting outside-block bounds
does not assume independence of different blocks. Replacing shared
coordinates by independent ones would not establish the stated premises.
Likewise, coverage of all
classified alternatives, exact arithmetic for each bound, and the analytic
transfer to the original game are separate obligations.

\subsection{The original certificate and the continuation archive}

\paragraph{Computational repository.}
The designated repository for the accompanying computational sources,
verification scripts, manifests, and evidence is
\url{https://github.com/sheilman77/levine_hat_problem}.
The complete distribution is supplied with this revision for upload to
that repository. It contains unchanged copies of the extracted global
certificate and continuation archive in \path{certificates/global/} and
\path{certificates/continuation/}, respectively. Its top-level README and
\path{REPRODUCING.md} give verification commands and distinguish archived
coverage audits from fresh numerical replays. The updated manuscript is
in \path{manuscript/}; the earlier proof files inside the frozen
certificates retain their original hashes.

The archive names and hashes below identify the original inputs to this
distribution. The analytic implication from their stated finite premises
is reproduced in this report. The other public references cited here do
not substitute for this specialized certificate.

The full global certificate is
\path{levine_two_player_certificate(1).zip}. Its associated manuscript,
\path{levine_two_player_below_0351.tex}, is dated 30 November 2026.
The full archive supplies the classification, recursive coupling evidence,
retained closures, exceptional-family dependencies, source manifests, and
verification entry points. Counts described there as ``fresh'' refer to
the original certificate construction: in particular, its selected cover
contains $2,831$ trees executed during that construction, together with
completed inherited traversals at sufficient cutoffs.

The separate continuation archive is
\path{levine_03501_proofs_and_checks.zip}; its report is dated
3 December 2026. It contains the restricted-results proofs and small exact
verifiers, unchanged copies of the capture and supplementary components,
and the audit receipts discussed below. It does not replace the full
global archive. Its elementary fixed-continuation theorem and six-sign
obstruction do not depend on the global upper bound. Its numerical
restricted coarsening corollary additionally uses $S_*\le129/320$.

The strengthened EAA inequality belongs to the restricted coarsening
appendix: it extends that decoder's sufficient range to $D<1/16$.
It is not needed for the global $449/1280$ proof, which uses the original
$D_0\le1/24$ decoder. Neither the restricted sub-$0.3501$ result nor a
local-method obstruction is an unrestricted bound of that size.

\subsection{What the recorded audits and replays checked}

The following statements describe restored receipts from the preceding
continuation. They are not claims that the large searches were rerun in
preparing this consolidated report.

\begingroup\raggedright
\subsubsection*{Complete default integration audit}
\path{prior_global_audit.json} records
\path{PASS_COMPLETE_GLOBAL_CERTIFICATE}, with all $4,194$ required anchor
cases complete and the exact target $449/1280$. The audit checked the
archived coverage, retained closures, component interfaces, exact transfer
arithmetic, manifests, and manuscript/build binding. Its explicit fields
are \path{fresh_arithmetic_components=false},
\path{full_traversal_replay=false}, and
\path{classification_rank_input_origin=archived_premises_only}.
Thus this successful integration audit did not regenerate the entire
Bell--14 rank array or repeat every classification and coupling tree.
The recorded elapsed time is $67.96$ seconds.

\subsubsection*{Separate full quartet replay}
\path{quartet_fresh_replay.json} records a successful capture-component
verification with \path{full_quartet_replay=true}. It rebuilt and executed
the enumeration of all $372,939$ quartet prototypes and the twelve
compatibility enumerations, and checked the marker-transfer and exact
capture constants. Its recorded elapsed time is $22.46$ seconds.

\subsubsection*{Separate strengthened EAA replay}
\path{eaa_fresh_replay.json} records
\path{eaa_full_case_replay=true}: all $23,936$ declared-family cases and
$2,371,584$ physical colorings were rerun, together with the small
supplementary method-limit checks. The recorded elapsed time is $2.47$
seconds. This supplements, rather than replaces, the quartet classification.
\endgroup

The global audit's successful status is therefore a complete audit of the
archived certificate, not a fresh traversal of all of its large searches.
The two separately recorded finite replays have the narrower scopes just
specified. Exact successful receipts for the new restricted arithmetic
and the six-sign obstruction are also retained in the continuation archive.

\subsection{File identities and reproduction}

\paragraph{Checks for the repository distribution.}
The original global archive was recovered and its complete manifest was
checked against the supplied files. The default global integration audit
was rerun, checking the archived coverage, interfaces, retained closures,
and exact transfer arithmetic. Its successful receipt retains
\path{fresh_arithmetic_components=false} and
\path{full_traversal_replay=false}: this is a fresh execution of the
audit, not a new traversal of every classification or coupling tree.
The restricted arithmetic and six-sign obstruction were also rerun, as
were the full quartet/compatibility calculation and the strengthened EAA
enumeration. The latter two receipts record
\path{full_quartet_replay=true} and \path{eaa_full_case_replay=true}.
The distribution's \path{validation/} directory separates these new
receipts and logs from the frozen historical evidence.

Preparation of this report included checking the recovered files against
all $47$ entries of the continuation manifest, the $16$ entries of the
capture manifest, and the $20$ entries of the supplement manifest.
These integrity checks identify the sources and receipts; they do not
substitute for executing their numerical programs. The recovered
continuation ZIP has $261,679$ bytes and SHA-256
\begin{quote}\small
\path{49e166f14d73f5adcbc88657d9894fab80b060dd1b3ba1103104386b32a1ff1d}.
\end{quote}
The global manifest identifier recorded by the successful original-package
audit is
\begin{quote}\small
\path{339efcde162b31f9165e0b699343aeff688c98ccc45e1f78488f7e2b810a7880}.
\end{quote}
The latter identifies the audited global manifest; it is not asserted to
be a hash of the full ZIP. The recovered full global ZIP has
$120,148,855$ bytes and SHA-256
\begin{quote}\small
\path{d0d4d14d0d64d2347295ccf1ec9ebc4a9028e92e21c7a44db611171f1b2db2f8}.
\end{quote}
Its contents are supplied extracted, preserving the nested dependency
archives, source files, logs, and manifests byte for byte.
The capture component identifies itself as
\path{NONTRIANGLE_RECURSIVE_CAPTURE_129_20}; its manifest digest matches
the one recorded in the separate full-quartet receipt.

From \path{certificates/global/} in the upload distribution, the
default integration audit is
\begin{verbatim}
python3 verify.py --output-dir ../../work/global_audit
\end{verbatim}
Its README gives the additional component-arithmetic and full-traversal
commands. The scripts below overwrite their adjacent result JSON files,
so run them in a working copy of \path{certificates/continuation/}, as
specified in \path{REPRODUCING.md}, to preserve the frozen manifest:
\begin{verbatim}
python3 verify_new_results.py
python3 verify_global_vector_obstruction.py
\end{verbatim}
The full inherited finite-premise replays are
\begin{verbatim}
python3 inherited_capture/verify_capture.py --full \
  --output-dir ../quartet_replay
python3 inherited_supplement/verify.py --eaa \
  --work ../supplement_replay
\end{verbatim}
Each backslash continues the same shell command onto the next line.
Use new or empty output directories outside the frozen component
folders. The small checks use Python's standard library; the full quartet
replay additionally needs a C++17 compiler, and the strengthened EAA replay
needs NumPy. All successful finite comparisons are exact integer or
rational computations. The mathematical reduction remains necessary in
addition to those executable checks.
\appendix
\section{Exact response to the standard cyclic strategy}

The results in these appendices come from the research continuation
whose verification is recorded in Section~\ref{sec:verification}.
They sharpen conclusions under explicit
structural hypotheses or explain limitations of a proposed extension.
They do not improve the unrestricted bound in Theorem~\ref{thm:global}.

Partition the coordinates into ordered triples, numbered $\ell=0,1,\ldots$.
The selector $f_0$ skips monochromatic triples and, in the first mixed
triple, selects the unique position $i$ with
$Y_i=+1$ and $Y_{i+1}=-1$, where indices within a triple are cyclic.
The reverse selector $g_0$ selects the unique position with
$X_i=+1$ and $X_{i-1}=-1$. Both terminate almost surely.

For related finite-height best-response results, see Ruget's
Proposition~6 for the Carter strategies~\cite{ruget2026}.
The proof below treats the infinite cyclic strategy directly and supplies
quantitative loss estimates; it does not assume an identification with
that finite family.

\begin{lemma}[Exact response and stability]\label{cont:lem:response}
The unique best response to $f_0$, up to a null set, is $g_0$, and
$S(f_0)=2/5$. If $R(X)\ge1$ is the number of the first mixed triple and
$\varepsilon=\Prob(g(X)\ne g_0(X))$, then
\begin{align}
P_{\rm win}(f_0,g)
&\le\frac7{20}-\frac38\E[4^{-R}\ind_{\{g\ne g_0\}}],\label{cont:eq:weighted}\\
P_{\rm win}(f_0,g)
&\le\frac7{20}-\frac3{40}\varepsilon^2.\label{cont:eq:unweighted}
\end{align}
\end{lemma}
\begin{proof}
The first-level coefficient matrix, with output indices as rows, is block
diagonal. Its block on triple $\ell$ is
\[
4^{-(\ell+1)}
\begin{pmatrix}1&-1&0\\0&1&-1\\-1&0&1\end{pmatrix}.
\]
For later input coordinates, off-block coefficients vanish by independence.
For earlier coordinates, the corresponding preceding triple must be
monochromatic; reversing its common sign preserves the selection event
and negates that coordinate, so the coefficient again vanishes.
Thus the conditional score of choosing position $j$ in triple $\ell$ is
\[
\E_Y[x_{f_0(Y)}Y_j]
=4^{-(\ell+1)}(x_j-x_{j-1}).
\]
The first mixed triple has one positive score, one zero score, and one
negative score. Its positive score is $2\,4^{-R}$, whereas every later
score is at most $2\,4^{-(R+1)}$. Therefore the maximizing position is
uniquely $g_0(x)$, and
\[
S(f_0)=\sum_{r\ge1}\frac34\,4^{-(r-1)}\,2\,4^{-r}
=\frac{3/8}{1-1/16}=\frac25.
\]
Any other choice loses at least $(3/2)4^{-R}$ in signed score, proving
\eqref{cont:eq:weighted}.

To obtain \eqref{cont:eq:unweighted}, an event of probability $\varepsilon$
minimizes its $4^{-R}$-weighted mass by using the latest stopping levels.
Choose $r$ such that $q/4\le\varepsilon\le q$, where
$q=\Prob(R\ge r)=4^{-(r-1)}$. The minimum weighted mass is
\[
\frac{q\varepsilon}{4}-\frac{q^2}{20}.
\]
Subtracting $\varepsilon^2/5$ and writing $t=\varepsilon/q$ gives
$q^2(4t-1)(1-t)/20\ge0$. Hence the weighted mass is at least
$\varepsilon^2/5$, as required. The case $\varepsilon=0$ is immediate.
\end{proof}

This lemma proves optimality against a fixed selector. It does not allow
both selectors to vary freely. Section~\ref{cont:sec:splice} gives a precise
reason that this distinction cannot be discarded.

\section{A restricted class with the sharp winning constant}

Let $M=\{y:y_1=y_2=y_3\}$ and $R=M^c$. In this section a \emph{head}
is one of positions $1,2,3$, and a \emph{tail} is any later position.

\begin{theorem}\label{cont:thm:fixedtail}
Suppose $f=f_0$ almost surely on $M$ and
\[
b:=\Prob(Y\in R,\ f(Y)\ne f_0(Y))\le\frac9{80}.
\]
Then $S(f)\le2/5$. Thus the sharp winning probability for this class is
$7/20$, attained by $(f_0,g_0)$.
\end{theorem}

The requirement on $M$ fixes the whole standard recursive continuation
there. The theorem allows arbitrary measurable changes on the specified
small mixed-input set. It does not impose the same restriction on the
other player, whose strategy is completely unrestricted.

\begin{proof}
Against $f_0$, on a mixed first triple the prescribed reverse head has
conditional signed score $1/2$. Every wrong head has score at most zero,
and every tail has score at most $1/8$, by Lemma~\ref{cont:lem:response}.
The margins are therefore $1/2$ against another head and $3/8$ against
a tail.

Start with any opponent $g$. On mixed first triples replace its choice
by a best response to $f$, breaking ties toward the prescribed reverse
head; leave its monochromatic choices unchanged. This only increases
the score. Such maxima exist: the coordinate coefficients of the bounded
function $y\mapsto x_{f(y)}$ are square summable and tend to zero, while
the prescribed head's coefficient is at least $1/2-2b>0$.

Changing $f_0$ on mass $b$ alters a difference of two conditional scores
by at most $4b$. Since $4b\le9/20<1/2$, every mixed-input departure of
the modified $g$ is to a tail. Let its probability be $a$. Repair $g$ to
$\bar g$ by using the prescribed reverse head on mixed first triples,
keeping its original choices on $M$. The $3/8$ margin gives
\begin{equation}\label{cont:eq:firstloss}
S(f_0,g)-S(f_0,\bar g)\le-\frac38a.
\end{equation}

Write $b=b_H+b_T$ for the head and tail deviations of $f$. Against the
exact mixed-input rule of $\bar g$, the prescribed forward head has
margin at least $1/2$ over another head and $1/4$ over a tail. Indeed,
the mixed opposing event gives head scores $(1/2,0,-1/2)$ in some order
and gives tail scores zero. The opposing monochromatic contribution is
common to all three heads. Its possible advantage for a tail is bounded by
\[
\E[\ind_M|X_j-T|]=\frac14,
\]
where $T$ is the common head sign on $M$. This bound allows arbitrary
measurable continuation and head reuse by $\bar g$. Therefore
\begin{equation}\label{cont:eq:secondloss}
S(f,\bar g)-S(f_0,\bar g)\le-\frac12b_H-\frac14b_T.
\end{equation}

The remaining bilinear correction is
\[
\E[(X_{f(Y)}-X_{f_0(Y)})(Y_{g(X)}-Y_{\bar g(X)})].
\]
Its magnitude is at most four, and it is supported where both players
deviate. For a fixed error of $f$, the old and new selected $X$ signs
differ on mixed first triples with probability $1/2$ for a head error
and $3/8$ for a tail error. Thus \eqref{cont:eq:firstloss} and
\eqref{cont:eq:secondloss} give
\begin{align}\label{cont:eq:repairbound}
S(f,g)-S(f_0,\bar g)
\le{}&-\frac38a-\frac12b_H-\frac14b_T\nonumber\\
&+4b_H\min(a,1/2)+4b_T\min(a,3/8).
\end{align}
For fixed $a,b$, this expression is affine in $b_H\in[0,b]$.
At the two endpoints, its maxima over $a\ge0$ are respectively
\[
\max\{-b/2,-3/16+3b/2\},\qquad
\max\{-b/4,-9/64+5b/4\}.
\]
Both are nonpositive when $b\le9/80$. Consequently
$S(f,g)\le S(f_0,\bar g)\le2/5$. The initial best-response modification
only increased the original score, so the conclusion holds for the
original arbitrary opponent as well.
\end{proof}

The radius $9/80$ is a sufficient radius, not a claimed optimal radius.
The proof above uses no computational premise and does not depend on
\eqref{eq:global-bound}.

\section{A sub-\texorpdfstring{$0.3501$}{0.3501} theorem from a cyclic coarsening}

\begin{definition}
A selector $f$ has a \emph{three-class cyclic coarsening with error
$\delta$} if there are three distinguished visible coordinates, a
partition of its output labels into three classes, and a fixed cyclic
rule on the distinguished triple such that
\[
\Prob(\text{distinguished triple mixed and the class of }f(Y)
          \text{ disagrees with the rule})\le\delta.
\]
No restriction is imposed on monochromatic distinguished triples.
The three classes may each contain many physical output labels.
\end{definition}

\begin{theorem}[Coarsening bound]\label{cont:thm:coarsening}
Assume the finite quartet premises specified below. If $f$ has a
three-class cyclic coarsening with $\delta\le1/16$, then
\begin{equation}\label{cont:eq:mainclass}
S(f)\le\max\left\{\frac{51}{128}+\delta,
                         \frac38+\frac{\Sstar}{16}\right\}.
\end{equation}
\end{theorem}

\begin{corollary}\label{cont:cor:restricted}
Using the separately certified bound $\Sstar\le129/320$, such a
selector satisfies
\begin{equation}\label{cont:eq:winningclass}
\sup_g P_{\rm win}(f,g)
\le\max\left\{\frac{179}{512}+\frac\delta4,
                         \frac{7169}{20480}\right\}.
\end{equation}
In particular, if $\delta\le9/5120$, then
\[
\boxed{\sup_g P_{\rm win}(f,g)
\le\frac{7169}{20480}=0.350048828125<0.3501.}
\]
More generally the right side of \eqref{cont:eq:winningclass} is strictly
below $0.3501$ whenever $\delta<157/80000$.
\end{corollary}

\subsection{The finite premises and the improved decoder}

Here is the exact role of the inherited computation. Encode finitely
many output labels by independent markers, append two class coordinates,
and write a row map with exact cyclic projection as $R'=(Q,Z)$, where
$Z\in\F^{d-2}$. Put $N=2^{d-2}$. For $x\in\F^{d-2}$, define
\[
H_x=(-1)^{x\cdot Z},\qquad
V_x=\sum_{c\in\F^2}w(H_x(-1)^{c\cdot Q}),
\]
where $w(h)=\sup_j\E[hY_j]-\inf_j\E[hY_j]$.
The finite classification divides the maximizing quartet tables into
56 cyclic types A, 168 exceptional sharp types E, and remaining types B.
Set $d_x=13/4-V_x$ and $D=N^{-1}\sum_xd_x$.

The exact premises are:
\begin{enumerate}
\item $d_x\ge0$ for every quartet, and $d_x\ge1/8$ for type B.
\item For type A, its fiber sign differs from a prescribed cyclic
character on mixed inputs with unconditional probability at most $d_x/4$.
\item The compatibility inequalities are
\begin{align*}
d_e+2d_x+2d_{e+x}&\ge\frac12 &&(e\in E,\ x,e+x\in A),\\
2d_a+d_e+d_{a+e}&\ge\frac14 &&(a\in A,\ e,a+e\in E),\\
d_x+d_y+d_{x+y}&\ge\frac{15}{32} &&(x,y,x+y\in E).
\end{align*}
\end{enumerate}
They retain all physical label identifications and the character identity
$H_xH_y=H_{x+y}$. The recorded full quartet replay covered 372,939 prototypes and
the inherited compatibility cases. The strengthened first inequality
was checked in the December 3 continuation over 23,936 label patterns
and 2,371,584 physical colorings. Both were rerun for the repository
package. The source verifiers and receipts accompany this report as
described in Section~\ref{sec:verification}.

\begin{lemma}\label{cont:lem:decoder}
Under these premises, if $D<1/16$, the exact-projection row map is within
unconditional mixed-input error $D/2$ of three fixed distinct rows.
\end{lemma}
\begin{proof}
Suppose an E quartet has deficit less than $1/8$, and choose one with
minimum deficit $m=d_e<1/8$. It is nonzero, since $V_0\le3$.
Pair the character group as $\{x,x+e\}$. An A,A pair has deficit sum
at least $1/4-m/2>1/8$. An A,E pair has
\[
d_A+d_E\ge\frac18+\frac{d_E-m}{2}\ge\frac18.
\]
An A,B pair has deficit sum at least $1/8$. An E,E pair has sum at
least $15/32-m>1/8$, and E,B and B,B pairs also have sum at least
$1/8$. Summing the $N/2$ pairs gives $D\ge1/16$, a contradiction.
Thus every non-A quartet has deficit at least $1/8$.

Write $a=|A|/N$, $t=2a-1$, and $D_A=N^{-1}\sum_{x\in A}d_x$.
Then $a>1/2$ and
\[
D_A\le D-\frac{1-a}{8}\le D(2a-1)=Dt,
\]
where the second inequality uses $D<1/16$. The character code restricted
to A has minimum Hamming distance at least $tN/2$. The A-type error
premise bounds the sum of conditional expected distances on the three
mixed branches by $ND_A$. Each branch has probability $1/4$.

For completeness, if a closest codeword to a target is at distance
$m_0$, the code distance is $\Delta$, and a random codeword differs
from that closest codeword with probability $p$, its expected target
distance $e$ satisfies $e\ge m_0+p(\Delta-2m_0)$. When
$e<\Delta/2$, this implies $p\le e/\Delta$.
Here that condition holds because
$D_A/(2t)\le D/2<1/32<1/8$. Summing the three decoded branch errors
therefore gives at most $D_A/(2t)\le D/2$. The decoded rows are
distinct because their class coordinates differ.
\end{proof}

\subsection{Transfer to the original independent-hat game}

We also use the arbitrary-continuation cyclic capture lemma from the
earlier package: if one physical selector is within unconditional
mixed-input error $3/32$ of three distinct prescribed physical outputs, its
best-response signed value is at most
\begin{equation}\label{cont:eq:capture}
\frac38+\frac{\Sstar}{16}.
\end{equation}
This lemma permits arbitrary continuation on monochromatic inputs and
reuse of head labels. It is distinct from Theorem~\ref{cont:thm:fixedtail}.

The proof, including the antipodal error-set estimate and the
bilinear repair bound, is given in Section~\ref{sec:capture}. Replacing
the finite-output residual bound there by the unrestricted value $S_*$
gives exactly \eqref{cont:eq:capture}.

\begin{proof}[Proof of Theorem~\ref{cont:thm:coarsening}]
First suppose $f$ has finitely many outputs. Embed the original game
in the even positions, consistently relabeling observed and selected
coordinates, and let $f$ ignore the odd positions. This preserves
$S(f)$: its original coefficient sequences tend to zero, so adjoining
attained zero coefficients does not change their suprema. Its independent
marker embedding in $\F^d$, including the two class coordinates, now
has optimized total character width $T(R)=2qS(f)$, where $q=2^d$,
with infinitely many ignored coordinates supplying an attained zero.
Correct the class coordinates on their error set, leaving the other
coordinates fixed. Changing a row flips exactly half the characters;
each changed character-edge term has magnitude at most four. Thus
\[
T(R')\ge T(R)-2q\delta,
\qquad
D=\frac{13}{4}-\frac{T(R')}{q/4}
\le\frac{13}{4}-8S(f)+8\delta.
\]
If $S(f)\le51/128+\delta$, the first arm of \eqref{cont:eq:mainclass}
already applies. Otherwise $D<1/16$. Lemma~\ref{cont:lem:decoder} and
restoration of the class errors place the original row map within
\[
\delta+D/2<\delta+1/32\le3/32
\]
of three fixed rows. Each is an actual physical output marker: an
absent marker would cause error on its entire mixed branch, of mass
$1/4$. The physical capture lemma now gives the second arm of
\eqref{cont:eq:mainclass}.

For countably many outputs, truncate within each of the three classes,
sending omitted labels to a fixed representative of the same class.
This preserves the class error exactly and changes $S(f)$ by at most
twice the edited probability, which tends to zero. Passing to the limit
proves the stated result.
\end{proof}

The scalar identities for Corollary~\ref{cont:cor:restricted} are
\[
\frac38+\frac{129/320}{16}=\frac{2049}{5120},\quad
\frac{1+2049/5120}{4}=\frac{7169}{20480},\quad
\frac{2049}{5120}-\frac{51}{128}=\frac9{5120}.
\]
The tolerance $\delta\le1/640$ similarly suffices to decode any strict
hypothetical counterexample with $S(f)>2/5$. This does not itself
prove sharpness for one arbitrary selector: its residual game need not
inherit the coarsening condition. A global minimum-output induction
would still need the structural premise for every strict counterexample.

\section{An exact obstruction to bounding each block separately}

The main proof extracts a four-dimensional character core with a globally
maximal three-dimensional Fano section. Write $A$ for that section's
actual score and $J$ for its eight-frequency complement. The local
threshold is $B=16s$ when the proposed signed bound is $s$; the
corresponding winning bound is
\begin{equation}\label{cont:eq:Bnormalize}
\frac14+\frac{B}{64}.
\end{equation}
The fallback requires $B<4004/625=6.4064$.

One possible continuation would attempt to show that each outside
sixteen-frequency block has score at most $2B$. The following example
rules out deriving that assertion solely from the listed local
constraints, even after strengthening them substantially.

\begin{theorem}\label{cont:thm:obstruction}
There is a deterministic row rule on six independent fair signs and
31 specified character pairs in $\F^5$ with the following properties:
\begin{enumerate}
\item All 31 pairs attain their actual coefficient maxima and minima,
including the reserved zero coefficient.
\item A selected inside Fano section is maximal among all 155 Fano
sections in rank five, with $A=25/4$.
\item Its complementary core score is $J=103/16$ and its outside block
score is $103/8=2J$.
\end{enumerate}
For this fixed outside block, the exact threshold attainable using all
core complement multipliers is $103/16$. Thus the listed constraints
cannot force every block to have score at most $2B$ for $B<103/16$.
\end{theorem}

\subsection{The explicit example}

Put $\chi_a(r)=(-1)^{a\cdot r}$. The core pairs in frequency order
$1,\ldots,15$ are
\[
\begin{gathered}
(0,1),(3,0),(0,1),(3,4),(0,1),(1,4),(0,1),\\
(2,1),(2,0),(2,1),(2,0),(2,1),(2,0),(2,1),(2,0).
\end{gathered}
\]
The outside pairs in frequency order $16,\ldots,31$ are
\[
\begin{gathered}
(5,3),(0,1),(5,0),(0,1),(5,4),(0,1),(0,3),(0,1),\\
(2,1),(2,0),(2,1),(2,0),(2,1),(2,0),(2,1),(2,0).
\end{gathered}
\]
Write $Y_j=(-1)^{b_j}$ and $w=\sum_{j=0}^52^jb_j$. If
$w\bmod8$ is $1,2,3,4,5,6$, set the row $R(w)$ equal to
$9,0,0,8,9,8$, respectively. For monochromatic heads use the table below,
with $t=\lfloor w/8\rfloor$:
\begin{center}
\begin{tabular}{c|rrrrrrrr}
\toprule
$t$&0&1&2&3&4&5&6&7\\
\midrule
$w\bmod8=0$&0&14&0&6&25&15&25&15\\
$w\bmod8=7$&13&13&1&1&25&5&17&0\\
\bottomrule
\end{tabular}
\end{center}
Let $w_a=\E[\chi_a(R)(Y_{u_a}-Y_{v_a})]$. For $1\le a\le31$
all scores are one except
\[
w_2=w_4=w_{16}=w_{18}=\frac14,
\qquad
w_6=w_{20}=w_{22}=\frac3{16}.
\]
The selected Fano section is
$H=\{1,4,5,8,9,12,13\}$, the nonzero part of the core hyperplane
with normal 2. Direct summation gives
\[
A=\frac{25}{4},\qquad
U_{\rm core}=\frac{203}{16},\qquad
J=U_{\rm core}-A=\frac{103}{16},\qquad
U_{\rm outside}=\frac{103}{8}.
\]

The standard-library verifier in the continuation archive checks all 64 sign words, every
chosen extremal pair, and every one of the 155 Fano sections. There are
64 sections attaining $25/4$, and none exceeding it. It also verifies
that the actual outside score equals its absolute-block score.

\subsection{Matching upper certificate and scope}

Let $D(Y,r)$ be the outside polynomial with its extra character factored
out, and let $C_2(Y,r)$ be the core complement with normal 2. Exact
pointwise maximization on the same 64 sign words gives
\[
\E\max_{r\in\F^4}(|D(Y,r)|+C_2(Y,r))=\frac{309}{16}.
\]
Thus $\E C_2\ge B$ implies
\[
\E|D|\le\frac{309}{16}-B\le2B
\quad\text{if }B\ge\frac{103}{16}.
\]
The deterministic witness gives the reverse obstruction, so the
threshold is exact for this block, even with block-dependent nonnegative
multipliers on all fifteen core complements. Adding the rank-five
maximality and extremality constraints does not remove the witness.

The associated numerical method threshold is
\[
\frac14+\frac{103/16}{64}=\frac{359}{1024}=0.3505859375.
\]
\emph{This is neither a lower nor an upper bound for $V_2$.} Indeed,
the example's total rank-five width is
\[
\frac{409}{16}=\frac{128}{5}-\frac3{80}<\frac{128}{5}.
\]
Treating its eleven distinct rows as eleven independently marked
physical outputs and computing the best response exactly gives
\[
S(f)=\frac{12911}{32768},\qquad
\sup_gP_{\rm win}(f,g)=\frac{45679}{131072}
=0.34850311279296875<0.35.
\]
The example requires a proof extension to use additional information,
for example the global high-score hypothesis, relations between different
outside blocks, or the full independent-marker structure. It does
not show that a strategy satisfying that high-score hypothesis exists.

\section{Why local strategy optimality is not a global proof}\label{cont:sec:splice}

For any measurable continuation pair $(h,k)$, run the standard cyclic
pair for at most $m$ triples. If all $m$ observed triples are
monochromatic, apply the continuation to the tail and shift its
selected coordinate by $3m$. Use the same physical relabeling for
observation and output coordinates on both sides.

The resulting pair $(f_m,g_m)$ satisfies the exact identity
\begin{equation}\label{cont:eq:splice}
P_{\rm win}(f_m,g_m)
=\frac7{20}+16^{-m}\left(P_{\rm win}(h,k)-\frac7{20}\right).
\end{equation}
To see this in signed normalization, mismatched stopping depths give
zero expectation: the earlier selected triple on the other stack is
monochromatic with a fair common sign, ignored by that player's prefix
rule and independent of the later data. When both stop at block $r$,
the conditional signed score is $2/3$ and the probability is
$(3/4)^2 16^{-(r-1)}$. The both-continue rectangle has probability
$16^{-m}$ and contributes the continuation score. Summing proves
\eqref{cont:eq:splice}, including for infinite measurable continuations.

Each spliced selector differs from its infinite cyclic baseline with
probability at most $4^{-m}$. Therefore any hypothetical pair beating
$0.35$ would produce pairs beating $0.35$ arbitrarily close in probability
to the cyclic pair. A bilateral local-maximum theorem in an unrestricted
positive probability neighborhood would already imply the global
conjecture. This explains the fixed-continuation restriction in
Theorem~\ref{cont:thm:fixedtail}.

For a genuinely forced cyclic prefix layer, Theorem~\ref{thm:global} does give
\[
P_{\rm win}\le\frac{21}{64}+\frac{449/1280}{16}
=\frac{7169}{20480}<0.3501.
\]
But there is no argument here forcing such a prefix in every candidate
strategy. Applying this recurrence directly to the unrestricted
supremum would assume the missing structural statement.

\section{The unresolved global step}

Corollary~\ref{cont:cor:restricted} would settle the fallback if one proved
that every selector with $S(f)>2049/5120$ admits its stated cyclic
coarsening with $\delta\le9/5120$. This would give the uniform bound
$V_2\le7169/20480<0.3501$. An extraction statement only for strategies
exceeding $0.3501$ would instead give $V_2\le0.3501$, which would not
establish the requested strict inequality for the supremum.
No such universal extraction theorem was established.
Likewise, Theorem~\ref{cont:thm:fixedtail} does not cover arbitrary
monochromatic continuations.

The existing classification also cannot simply be run at a new scalar
cutoff without new work. The cutoff $129/20$ requires 4,194 anchor
cases; the fallback cutoff $4004/625$ requires 7,391. Among the existing
1,572 retained tables, 174 scalar closures in 11 canonical classes lie
above the fallback cutoff, in addition to the already known exceptional
families. These are coverage and inequality gaps, not rounding errors.

The exact obstruction shows that even a complete retuning of the proposed
single-block inequalities would not suffice in their present form. A
successful extension must obtain additional information beyond the
listed local constraints. Possibilities include concentration into a
cyclic coarsening, fuller use of independent physical output markers,
or an aggregate inequality charging an exceptional block against
deficits elsewhere. None of those assertions is proved by this report.

\clearpage
\phantomsection
\section*{Acknowledgments}
\addcontentsline{toc}{section}{Acknowledgments}

This work was supported by a grant from OpenAI providing a complimentary
GPT Pro subscription. The subscription supported the ChatGPT-assisted
research, code development, and computational work reported in this
manuscript.

\phantomsection


\addcontentsline{toc}{section}{References}

\begin{thebibliography}{99}\raggedright

\bibitem{khovanova}
Tanya Khovanova,
\emph{How Many Hats Can Fit on Your Head?},
Tanya Khovanova's Math Blog, 8 April 2011.
\url{https://blog.tanyakhovanova.com/2011/04/how-many-hats-can-fit-on-your-head/}.

\bibitem{friedrichlevine}
Tobias Friedrich and Lionel Levine,
Fast simulation of large-scale growth models,
\emph{Random Structures \& Algorithms} \textbf{42} (2013), no.~2,
185--213.
\url{https://doi.org/10.1002/rsa.20412}.
Preprint: \url{https://arxiv.org/abs/1006.1003}.

\bibitem{karivyeroshkin}
Jonathan Kariv and Dmytro Yeroshkin,
\emph{On a Certain Cooperative Hat Game},
arXiv:1407.4711v1, 17 July 2014.
\url{https://arxiv.org/abs/1407.4711v1}.

\bibitem{karivvanaltenyeroshkin}
Jonathan Kariv, Clint van Alten, and Dmytro Yeroshkin,
\emph{Computing optimal strategies for a cooperative hat game},
arXiv:1407.4711v5, 30 August 2017, 12 pp.
\url{https://arxiv.org/abs/1407.4711v5}.

\bibitem{buhler}
Joe Buhler, Chris Freiling, Ron Graham, Jonathan Kariv,
James R.~Roche, Mark Tiefenbruck, Clint Van Alten, and Dmytro Yeroshkin,
On Levine's notorious hat puzzle,
\emph{Integers} \textbf{21A} (2021), Paper A8, 52 pp.
\url{https://math.colgate.edu/~integers/graham8/graham8.pdf}.
Public repository copy, Zenodo, version 1:
\url{https://doi.org/10.5281/zenodo.10687792}.
Also reprinted in \emph{Number Theory and Combinatorics:
A Collection in Honor of the Mathematics of Ronald Graham},
Bruce M.~Landman, Florian Luca, Melvyn B.~Nathanson,
Jaroslav Ne\v{s}et\v{r}il, and Aaron Robertson, eds.,
De Gruyter, Berlin/Boston, 2022, pp.~115--166.
The reprint's DOI is \url{https://doi.org/10.1515/9783110754216-008}.

\bibitem{alonetal}
Noga Alon, Ehud Friedgut, Gil Kalai, and Guy Kindler,
The success probability in Levine's hat problem, and independent sets
in graphs,
\emph{SIAM Journal on Discrete Mathematics} \textbf{37} (2023), no.~4,
2717--2729.
\url{https://doi.org/10.1137/22M1515975}.
Preprint: \url{https://arxiv.org/abs/2208.06858v2}.

\bibitem{heilman}
Steven Heilman and Omer Tamuz,
\emph{A Fourier approach to Levine's hat puzzle},
arXiv:2503.09042v1, 12 March 2025, 14 pp.
\url{https://arxiv.org/abs/2503.09042v1}.
\url{https://doi.org/10.48550/arXiv.2503.09042}.

\bibitem{bouquet}
Cl\'ement Bouquet, Salah Chikhi, Timoth\'e Charles, Yanghao Zhou,
and Eric Wang,
\emph{An analytical framework for the Levine hats problem:
new strategies, bounds and generalizations},
arXiv:2508.01737v2, 19 April 2026, 40 pp.
\url{https://arxiv.org/abs/2508.01737v2}.
\url{https://doi.org/10.48550/arXiv.2508.01737}.

\bibitem{odonnell}
Ryan O'Donnell,
\emph{Analysis of Boolean Functions},
Cambridge University Press, Cambridge, 2014.
\url{https://doi.org/10.1017/CBO9781139814782}.

\bibitem{chang}
Mei-Chu Chang,
A polynomial bound in Freiman's theorem,
\emph{Duke Mathematical Journal} \textbf{113} (2002), no.~3, 399--419.
\url{https://doi.org/10.1215/S0012-7094-02-11331-3}.

\bibitem{impagliazzo}
Russell Impagliazzo, Cristopher Moore, and Alexander Russell,
An entropic proof of Chang's inequality,
\emph{SIAM Journal on Discrete Mathematics} \textbf{28} (2014), no.~1,
173--176.
\url{https://doi.org/10.1137/120877982}.

\bibitem{talagrand}
Michel Talagrand,
How much are increasing sets positively correlated?,
\emph{Combinatorica} \textbf{16} (1996), no.~2, 243--258.
\url{https://doi.org/10.1007/BF01844850}.

\bibitem{knuth}
Donald E.~Knuth,
\emph{The Art of Computer Programming, Volume 4A:
Combinatorial Algorithms, Part 1},
Addison-Wesley, Upper Saddle River, NJ, 2011.
ISBN 978-0-201-03804-0.
\url{https://cs.stanford.edu/~knuth/taocp.html}.

\bibitem{nijenhuiswilf}
Albert Nijenhuis and Herbert S.~Wilf,
\emph{Combinatorial Algorithms for Computers and Calculators},
second edition, Academic Press, New York, 1978.
ISBN 978-0-12-519260-6.
Author's edition information and download page:
\url{https://www2.math.upenn.edu/~wilf/website/CombAlgDownld.html}.

\bibitem{macwilliams}
F.~J.~MacWilliams and N.~J.~A.~Sloane,
\emph{The Theory of Error-Correcting Codes},
North-Holland Mathematical Library, vol.~16,
North-Holland, Amsterdam, 1977.
Author's book page: \url{https://neilsloane.com/doc/ms77.html}.

\bibitem{schrijver}
Alexander Schrijver,
\emph{Theory of Linear and Integer Programming},
Wiley-Interscience Series in Discrete Mathematics,
John Wiley \& Sons, Chichester, 1986.
ISBN 978-0-471-90854-8.
\url{https://ir.cwi.nl/pub/10206}.

\bibitem{landdoig}
A.~H.~Land and A.~G.~Doig,
An automatic method of solving discrete programming problems,
\emph{Econometrica} \textbf{28} (1960), no.~3, 497--520.
\url{https://doi.org/10.2307/1910129}.

\bibitem{applegate}
David L.~Applegate, William J.~Cook, Sanjeeb Dash, and Daniel G.~Espinoza,
Exact solutions to linear programming problems,
\emph{Operations Research Letters} \textbf{35} (2007), no.~6, 693--699.
\url{https://doi.org/10.1016/j.orl.2006.12.010}.

\bibitem{theoremdbproblem}
TheoremDB,
\emph{The value of Levine's two-player coin-index game},
problem P2912, reviewed research snapshot dated July 28, 2026.
Public repository record, accessed December 4, 2026.
\url{https://theoremdb.org/statements/P2912/}.

\bibitem{theoremdbreplay}
TheoremDB,
\emph{Exact all-partitions certificate for the 81/224 hint-matrix value},
record R448, recorded computation dated July 28, 2026.
Public computational record; replay material is marked partial and
source files are not attached in the accessed snapshot.
\url{https://theoremdb.org/records/levine-artifact-hint-partition-exhaustive/}.
Associated computation trace R453:
\url{https://theoremdb.org/records/levine-attempt-replay-81-224-certificate/}.
Accessed December 4, 2026.

\bibitem{ruget2026}
Fr\'ed\'eric Ruget,
\emph{New bounds in Levine's hat game, and a substitution theorem},
preprint, 28 November 2026, HAL hal-05886729v1.
\url{https://hal.science/hal-05886729v1}.
PDF: \url{https://hal.science/hal-05886729/document}.

\bibitem{song2026}
Yang Song,
\emph{Exact referee relaxations for Levine's two-player hat problem},
computer-assisted note with programs, 4 November 2026,
revised 10 November 2026.
\url{https://github.com/yangsong97/levine-hat-bounds}.
Version cited: commit \texttt{22a83421f4cd};
\href{https://github.com/yangsong97/levine-hat-bounds/blob/22a83421f4cdcb70a0ad3df4ee82145335772f37/paper/paper.md}
{fixed-version note}.

\end{thebibliography}
\end{document}